\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Zh}{\widehat{\mathbb Z}}
\newcommand{\Fh}{\widehat F}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\N}{\mathcal N}
\newcommand{\C}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\gen}[1]{\langle #1\rangle}

\title[On a remark of Jarden]{On a remark of Jarden about inverse limits\\ of free profinite groups}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
O.~V.~Mel'nikov asked whether a profinite group that is an inverse limit of free profinite quotients of finite rank must be free; this is Problem 15.59 of the Kourovka Notebook. In 1995 M.~Jarden remarked that the answer is no. The example is the free profinite product $G$ of a free pro-$p$ group of uncountable rank and a free profinite group of countably infinite rank. The reason given is that $G$ is an inverse limit of free profinite groups of countable rank, and that each of these is an inverse limit of free profinite groups of finite rank. This does not yet give one inverse system for $G$, and we show that some choice is needed: two free quotients of finite rank of a free profinite group of countably infinite rank need not have a common finitely generated refinement. We give a short construction of such a system, which completes the remark. The same construction works if the free pro-$p$ group is replaced by any profinite group that is an inverse limit of finitely generated projective quotients. We also obtain the analogous statement for pro-$\C$ groups whenever $\C$ is a variety of finite groups whose orders involve at least two primes. The existence of a non-free inverse limit has been checked in Lean~4 for a closely related group. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Problem 15.59 of the Kourovka Notebook~\cite{Kou}, posed by O.~V.~Mel'nikov, reads as follows:
\begin{quote}
Does there exist a profinite group $G$ that is not free but can be represented as a projective limit $G=\varprojlim(G/N_\alpha)$, where all the $G/N_\alpha$ are free profinite groups of finite ranks?

The finiteness condition on the ranks of the $G/N_\alpha$ is essential. Such a group $G$ cannot satisfy the first axiom of countability (O.~V.~Mel'nikov, \emph{Dokl.\ AN BSSR}, \textbf{24}, no.~11 (1980), 968--970 (Russian)).
\end{quote}
The answer is yes. It was stated by M.~Jarden in a remark in 1995, for a group described below. The purpose of this note is to supply a step that is missing from the reason given there.

For a cardinal $m$ let $\Fh_m$ be the free profinite group of rank $m$, and write $\Fh_\omega$ if $m=\aleph_0$. Let $p$ be a prime, let $m$ be an uncountable cardinal, let $P$ be the free pro-$p$ group of rank $m$, and let
\[
G=\Fh_\omega * P
\]
be the free profinite product. This is the group in \cite[Example~3.5, Part~B]{Jar95}, which Jarden attributes to Mel'nikov~\cite{Mel80}.

\begin{theorem}\label{thm:main}
The group $G$ is not a free profinite group, and there is a nonempty family $\N$ of closed normal subgroups of $G$ with the following properties.
\begin{enumerate}
\item[(i)] For every $N\in\N$ the group $G/N$ is a free profinite group of finite rank.
\item[(ii)] For all $N_1,N_2\in\N$ there is $N\in\N$ with $N\subseteq N_1\cap N_2$.
\item[(iii)] The intersection of all $N\in\N$ is trivial.
\end{enumerate}
Consequently the natural map $G\to\varprojlim_{N\in\N}G/N$ is an isomorphism of topological groups.
\end{theorem}

The existence of $\N$ follows from a more general statement. A profinite group $Q$ is \emph{projective} if every surjective homomorphism $r\colon D\to Q$ of profinite groups has a section, that is, a homomorphism $s\colon Q\to D$ with $r\circ s=\mathrm{id}_Q$.

\begin{theorem}\label{thm:general}
Let $R$ be a profinite group that has a nonempty family $\mathcal M$ of closed normal subgroups with trivial intersection such that $R/M$ is finitely generated and projective for all $M\in\mathcal M$, and such that any two members of $\mathcal M$ contain a third one. Then $\Fh_\omega*R$ has a nonempty family of closed normal subgroups with the properties {\rm(i)}, {\rm(ii)} and {\rm(iii)} of Theorem~\ref{thm:main}, so it is an inverse limit of quotients that are free profinite groups of finite rank.
\end{theorem}

\subsection*{What was known}
Jarden showed in \cite[Example~3.5]{Jar95} that $G$ is not free, that $G$ is projective, that every finite embedding problem for $G$ is solvable,\footnote{In Part~A of the example, the epimorphism $\gamma_2\colon F\to B$ with $\alpha\circ\gamma_2=\varphi|_F$ exists only if $\varphi(F)=A$. In general one has to replace $B$ by $\alpha^{-1}(\varphi(F))$ here, and then the argument given there works. We do not use this result.} and that $G=\varprojlim G_i$ for certain quotients $G_i=\Fh_\omega*P_i$, where $P_i$ is a free pro-$p$ group of rank $\aleph_0$. By Iwasawa's criterion $G_i\cong\Fh_\omega$. The example ends with a remark about Mel'nikov's question:
\begin{quote}
This is however already included in the present example. Indeed, each $G_i$ is the inverse limit of free profinite groups of finite rank. Hence, so is $G$.
\end{quote}
Each $G_i$ is the inverse limit of a system of quotients of finite rank, but the remark does not say how the systems for different $i$ can be combined into one system. In such a system any two quotients have to factor through a third one. The following observation shows that one cannot simply take all free quotients of finite rank of the groups $G_i$, even if there is only one $i$.

\begin{proposition}\label{prop:gap}
There are closed normal subgroups $N_1,N_2$ of $\Fh_\omega$ such that $\Fh_\omega/N_1$ and $\Fh_\omega/N_2$ are free profinite groups of rank $2$, but $\Fh_\omega/N$ is not finitely generated for any closed normal subgroup $N$ of $\Fh_\omega$ with $N\subseteq N_1\cap N_2$.
\end{proposition}

So some choice of quotients of finite rank is needed. The step that we supply is such a choice. We make it directly for $G$, without using the groups $G_i$. The argument is short, but we have not found it in the literature. The question does not seem to have been regarded as settled. The Kourovka Notebook lists it without a solution, L.~Ribes and P.~Zalesskii include it in their list of open questions \cite[Open Question~9.5.2]{RZ10}, and T.~Bar-On \cite[p.~2]{BO23} writes that it is still an open question whether an inverse limit of finitely generated free pro-$\C$ groups is free, with a reference to \cite{Mel80}. The paper \cite{BO23} also cites \cite{Jar95}, but not in connection with this question. We can also answer the question in this form. As in \cite{BO23}, a \emph{variety} $\C$ of finite groups is a class of finite groups that is closed under subgroups, quotients and finite direct products.

\begin{corollary}\label{cor:proC}
Let $\C$ be a variety of finite groups such that at least two primes divide orders of groups in $\C$. Then there is a pro-$\C$ group that is not a free pro-$\C$ group, but is the inverse limit of a system of quotients that are free pro-$\C$ groups of finite rank.
\end{corollary}

If $\C$ is the class of all finite $p$-groups for one prime $p$, there is no such group. Indeed, $H^2(-,\mathbb F_p)$ takes inverse limits of pro-$p$ groups to direct limits, so an inverse limit of free pro-$p$ groups has cohomological dimension at most $1$ and is therefore a free pro-$p$ group \cite[Chapter~7]{RZ10}.

According to the review Zbl~0534.20020 of \cite{Mel80}, Mel'nikov proved there that an inverse limit of free profinite groups with surjective maps is free if it has a countable base, and that the inverse limit of a system of surjective maps $\Fh(X_i)\to\Fh(X_j)$ is free if each of them takes the basis $X_i$ into $X_j\cup\{1\}$. By Theorem~\ref{thm:main}, this condition on the bases cannot be omitted, even if all $X_i$ are finite. For the first statement the review has the word ``separable'', which we take to mean that there is a countable base, in agreement with the comment in the Notebook.

\subsection*{Outline}
The idea is easiest to see for abelian groups, where one can use Pontryagin duality. The dual of $\Zh^k$ is $(\mathbb Q/\Z)^k$. The abelian group
\[
A=\bigoplus_{i=1}^\infty\mathbb Q/\Z\;\oplus\;\bigoplus_{y\in Y}\Z(p^\infty)
\]
with $Y$ uncountable is not a direct sum of copies of $\mathbb Q/\Z$, because its $p$-part is too large. But it is a directed union of subgroups that are isomorphic to $(\mathbb Q/\Z)^k$ with $k$ finite. To find such a subgroup that contains a given copy of $\Z(p^\infty)$, one adds to this copy the $p'$-part of a summand $\mathbb Q/\Z$ that has not been used yet. There are only countably many of these summands, but a finite subset of $Y$ needs only finitely many, and they can be used again for other finite subsets. Two subgroups of this kind are contained in a third one, which contains all the summands $\mathbb Q/\Z$ and all the copies of $\Z(p^\infty)$ that are involved in the two, and $p'$-parts of new summands. The proof of Theorem~\ref{thm:general} does the same with free groups. A quotient $Q$ of $G$ that is obtained by omitting almost all generators is finitely generated and projective, so there are a free profinite group $D$ of finite rank and a surjective homomorphism $r\colon D\to Q$ with a section $s$. The composition of $G\to Q$ with $s$ is in general not surjective. We make it surjective by sending finitely many spare generators of $\Fh_\omega$ to suitable elements of the kernel of $r$. The spare generators are trivial in $Q$, so $G\to Q$ still factors through the new map.

\subsection*{Conventions}
All homomorphisms between profinite groups are continuous, and $\gen{S}$ denotes the closed subgroup generated by $S$. A map $u\colon Z\to T$ from a set to a profinite group \emph{converges to $1$} if every open subgroup of $T$ contains $u(z)$ for all but finitely many $z\in Z$. A profinite group $F$ is \emph{free} if it has a subset $Z$, called a basis, such that the inclusion converges to $1$ and every map $u\colon Z\to T$ into a profinite group that converges to $1$ extends uniquely to a homomorphism $F\to T$. Then $Z$ generates $F$, and $|Z|$ is the rank of $F$. If $Z$ is finite, every map on $Z$ converges to $1$. Free pro-$p$ groups and free pro-$\C$ groups are defined in the same way, with pro-$p$ and pro-$\C$ groups $T$. We write $C_k$ for the cyclic group of order $k$. For the basic facts about profinite groups we refer to \cite{RZ10}.

\section{The group \texorpdfstring{$G$}{G}}\label{sec:G}

Let $X=\{x_1,x_2,\dots\}$ be a basis of $\Fh_\omega$ and let $Y$ be a basis of the free pro-$p$ group $P$, so that $|Y|=m$. Then $X\cup Y$ generates $G=\Fh_\omega*P$ and converges to $1$ in $G$. The group $G$ has the following universal property.

\begin{quote}
(U) Let $T$ be a profinite group and let $u\colon X\cup Y\to T$ be a map that converges to $1$ and for which $\gen{u(Y)}$ is a pro-$p$ group. Then $u$ extends uniquely to a homomorphism $G\to T$.
\end{quote}

Indeed, $u|_X$ extends to $\Fh_\omega\to T$ and $u|_Y$ extends to $P\to\gen{u(Y)}$, and these two homomorphisms define a homomorphism on the free product. Conversely, if $h\colon G\to T$ is any homomorphism, then $h|_{X\cup Y}$ converges to $1$ and $\gen{h(Y)}=h(P)$ is a pro-$p$ group.

\begin{lemma}\label{lem:nonfree}
The group $G$ is not free, and it does not satisfy the first axiom of countability.
\end{lemma}

\begin{proof}
For each $y\in Y$ there is by (U) a homomorphism $G\to C_p$ that maps $y$ to a generator and all other elements of $X\cup Y$ to $1$. So $\Hom(G,C_p)$ is uncountable. Let $q>p$ be a prime. A homomorphism $h\colon G\to C_q$ is trivial on $P$, because $h(P)$ is a pro-$p$ group, and $h(x_i)=1$ for almost all $i$. So $\Hom(G,C_q)$ is countable.

Suppose that $G$ is free with basis $Z$. For a finite group $T$, restriction to $Z$ is a bijection from $\Hom(G,T)$ to the set of maps $Z\to T$ with finite support. Choose an injective map of sets $\iota\colon C_p\to C_q$ with $\iota(1)=1$. Then $u\mapsto\iota\circ u$ induces an injective map $\Hom(G,C_p)\to\Hom(G,C_q)$, a contradiction.

If $G$ satisfied the first axiom of countability, there would be a sequence of open normal subgroups of $G$ such that every open subgroup contains one of them. Then every homomorphism $G\to C_p$ would factor through one of countably many finite groups, and $\Hom(G,C_p)$ would be countable.
\end{proof}

That $G$ is not free was proved in \cite[Example~3.5]{Jar95}. The proof there also compares $p$ with the other primes, and it gives more: no open subgroup of $G$ is isomorphic to a closed normal subgroup of a free profinite group. The proof above also shows that $G$ is not free on a profinite space, or on a pointed profinite space. One only has to replace the maps with finite support by continuous (pointed) maps.

\section{Proof of Theorems~\ref{thm:main} and~\ref{thm:general}}\label{sec:system}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Let $G=\Fh_\omega*R$ and let $x_1,x_2,\dots$ be a basis of $\Fh_\omega$. For an integer $n\ge0$ and $M\in\mathcal M$ let
\[
Q_{n,M}=\Fh_n*(R/M),
\]
where $\Fh_n$ has the basis $x_1,\dots,x_n$, and let $q_{n,M}\colon G\to Q_{n,M}$ be the surjective homomorphism that is the projection $R\to R/M$ on $R$ and satisfies $q_{n,M}(x_i)=x_i$ for $i\le n$ and $q_{n,M}(x_i)=1$ for $i>n$. A homomorphism $h$ on $G$ factors through $q_{n,M}$ if and only if $h(M)=1$ and $h(x_i)=1$ for all $i>n$.

The group $Q=Q_{n,M}$ is finitely generated. It is also projective. Indeed, if $r\colon D\to Q$ is a surjective homomorphism, then the surjective homomorphisms $r^{-1}(\Fh_n)\to\Fh_n$ and $r^{-1}(R/M)\to R/M$ have sections, and these two sections define a section of $r$ on the free product $Q$. Choose an integer $d\ge0$, a free profinite group $D$ with a basis $b_1,\dots,b_d$ and a surjective homomorphism $r\colon D\to Q$, and let $s\colon Q\to D$ be a section of $r$. We write $q=q_{n,M}$ and define a homomorphism $f=f_{n,M}\colon G\to D$ by
\begin{equation}\label{eq:f}
\begin{gathered}
f|_R=s\circ q|_R,\qquad f(x_i)=s(q(x_i))\quad(1\le i\le n),\\
f(x_{n+k})=s(r(b_k))^{-1}\,b_k\quad(1\le k\le d),\qquad f(x_i)=1\quad(i>n+d).
\end{gathered}
\end{equation}
The image of $f$ contains $s(q(R))$ and $s(q(x_i))$ for $i\le n$, so it contains $s(Q)$. Hence it contains $b_k=s(r(b_k))\cdot f(x_{n+k})$ for all $k$, and $f$ is surjective. Moreover
\begin{equation}\label{eq:rf}
r\circ f=q,
\end{equation}
because $r(f(x_{n+k}))=r(b_k)^{-1}r(b_k)=1=q(x_{n+k})$ for $1\le k\le d$, and on $R$ and the other $x_i$ this is clear from $r\circ s=\mathrm{id}_Q$.

We fix such choices for each pair $(n,M)$ and write $d_{n,M}$ for the number $d$ and $N_{n,M}$ for the kernel of $f_{n,M}$. Let $\N$ be the set of all $N_{n,M}$. We show that it has the required properties. The quotient $G/N_{n,M}\cong D$ is a free profinite group of rank $d_{n,M}$, so (i) holds. By \eqref{eq:rf} we have
\begin{equation}\label{eq:kernels}
N_{n,M}\subseteq\ker q_{n,M}.
\end{equation}

For (ii), let $N_k=N_{n_k,M_k}$ for $k=1,2$. Choose an integer $n$ with $n\ge n_k+d_{n_k,M_k}$ for $k=1,2$ and $M\in\mathcal M$ with $M\subseteq M_1\cap M_2$. By \eqref{eq:f}, the homomorphism $f_{n_k,M_k}$ is trivial on $M_k$ and on $x_i$ for $i>n_k+d_{n_k,M_k}$. So it factors through $q_{n,M}$. Together with \eqref{eq:kernels} this gives
\[
N_{n,M}\subseteq\ker q_{n,M}\subseteq N_1\cap N_2.
\]

For (iii), let $U$ be an open normal subgroup of $G$. Then $x_i\in U$ for almost all $i$. Since the members of $\mathcal M$ are compact, have trivial intersection and any two of them contain a third one, there is $M\in\mathcal M$ with $M\subseteq U\cap R$. So the projection $G\to G/U$ factors through $q_{n,M}$ for some $n$, and $N_{n,M}\subseteq\ker q_{n,M}\subseteq U$. The intersection of all $U$ is trivial.

It remains to show that the natural map $G\to\varprojlim_{N\in\N}G/N$ is an isomorphism. By (iii) it is injective. An element of the inverse limit is a compatible family of cosets $g_NN$. By (ii) any finitely many of these closed sets have a common point, so all of them have a common point, because $G$ is compact. Hence the map is surjective. A continuous bijection between compact Hausdorff spaces is a homeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:nonfree}, the group $G$ is not free. For a finite subset $A$ of $Y$ let $P_A$ be the free pro-$p$ group with basis $A$, and let $M_A$ be the kernel of the homomorphism $P\to P_A$ that is the identity on $A$ and trivial on $Y\setminus A$. Then $P/M_A\cong P_A$ is finitely generated, and it is projective \cite[Chapter~7]{RZ10}. A homomorphism from $P$ to a pro-$p$ group that is trivial on $Y\setminus A$ factors through $P_A$, so its kernel contains $M_A$. This implies $M_{A\cup B}\subseteq M_A\cap M_B$. It also implies that every open normal subgroup of $P$ contains some $M_A$, because it contains almost all elements of $Y$. So the intersection of all $M_A$ is trivial, and we can apply Theorem~\ref{thm:general} to $R=P$ and the family of all $M_A$.
\end{proof}

\section{Proof of Proposition~\ref{prop:gap}}\label{sec:gap}

Let $F$ be the free profinite group with basis $a,b$, and let $S=\prod_\ell\SL_2(\mathbb F_\ell)$, where $\ell$ runs through all odd primes. Let $\sigma\colon F\to S$ be the homomorphism for which all components of $\sigma(a)$ and of $\sigma(b)$ are
\[
\begin{pmatrix}1&1\\0&1\end{pmatrix}\qquad\text{and}\qquad\begin{pmatrix}1&0\\1&1\end{pmatrix},
\]
respectively. These two matrices generate $\SL_2(\Z)$, which maps onto $\SL_2(\Z/k\Z)$ for every $k\ge1$. If $k$ is a product of different odd primes $\ell_1,\dots,\ell_r$, then $\SL_2(\Z/k\Z)\cong\prod_i\SL_2(\mathbb F_{\ell_i})$. So the image of $\sigma$ is dense in $S$, and $\sigma$ is surjective. Let $Z=\prod_\ell\{\pm1\}$, a closed central subgroup of $S$, and let
\[
E=\{(u,v)\in F\times F:\sigma(u)\sigma(v)^{-1}\in Z\}.
\]
This is a closed subgroup of $F\times F$. It contains the diagonal, so both projections $\pi_1,\pi_2\colon E\to F$ are surjective. Since $Z$ is central, the map
\[
\tau\colon E\to Z,\qquad\tau(u,v)=\sigma(u)\sigma(v)^{-1},
\]
is a homomorphism. It is surjective, because for $z\in Z$ there is $u\in F$ with $\sigma(u)=z$, and then $(u,1)\in E$ and $\tau(u,1)=z$. The group $Z$ is an infinite profinite group in which every element has order at most $2$, so it is not finitely generated. Hence $E$ is not finitely generated.

The group $E$ has a countable base of open sets, so it is generated by a sequence that converges to $1$, and there is a surjective homomorphism $\pi\colon\Fh_\omega\to E$. Let $N_k$ be the kernel of $\pi_k\circ\pi$. Then $\Fh_\omega/N_k\cong F$, and $N_1\cap N_2$ is the kernel of $\pi$. If $N\subseteq N_1\cap N_2$ is a closed normal subgroup of $\Fh_\omega$, then $E$ is a quotient of $\Fh_\omega/N$, so $\Fh_\omega/N$ is not finitely generated. This proves Proposition~\ref{prop:gap}.

\section{Proof of Corollary~\ref{cor:proC}}\label{sec:proC}

Let $\C$ be as in the corollary. For a profinite group $H$ let $K(H)$ be the intersection of all open normal subgroups $U$ of $H$ with $H/U\in\C$. Then $H/K(H)$ is the largest pro-$\C$ quotient of $H$, and every homomorphism from $H$ to a pro-$\C$ group is trivial on $K(H)$. If $H$ is a free profinite group of finite rank, then $H/K(H)$ is a free pro-$\C$ group of finite rank.

There are primes $p<q$ that divide orders of groups in $\C$. Since $\C$ is closed under subgroups, it contains $C_p$ and $C_q$. Let $G$ and $\N$ be as in Theorem~\ref{thm:main} for this prime $p$ and some uncountable $m$, and let $K=K(G)$ and $\bar G=G/K$. Then $\Hom(\bar G,C_p)=\Hom(G,C_p)$ is uncountable and $\Hom(\bar G,C_q)=\Hom(G,C_q)$ is countable. As in the proof of Lemma~\ref{lem:nonfree}, it follows that $\bar G$ is not a free pro-$\C$ group.

For $N\in\N$ let $\bar N=NK/K$. This is a closed normal subgroup of $\bar G$, and $\bar G/\bar N\cong G/NK$. The group $G/NK$ is a pro-$\C$ group, because it is a quotient of $\bar G$. Every homomorphism from $G/N$ to a pro-$\C$ group is trivial on $NK/N$. So $G/NK$ is the largest pro-$\C$ quotient of the free profinite group $G/N$, and it is a free pro-$\C$ group of finite rank. The family of all $\bar N$ inherits property (ii) from $\N$. Let $U$ be an open normal subgroup of $G$ with $G/U\in\C$. By (ii) and (iii) and the compactness of $G$ there is $N\in\N$ with $N\subseteq U$, and then $NK\subseteq U$. The intersection of all these $U$ is $K$, so the intersection of all $\bar N$ is trivial. As in the proof of Theorem~\ref{thm:general}, it follows that $\bar G$ is the inverse limit of the groups $\bar G/\bar N$. This proves Corollary~\ref{cor:proC}.

\section{A variant with explicit sections}\label{sec:variant}

The formal proof described in Section~\ref{sec:provenance} uses a different group, for which one can write down the section $s$. We describe it here, so that the formal proof can be compared with the text.

Let $\eps$ be the element of $\Zh=\prod_\ell\Z_\ell$ whose component is $0$ for $\ell=3$ and $1$ for $\ell\ne3$. For an element $g$ of a profinite group let $g^\eps$ be the image of $\eps$ under the homomorphism $\Zh\to\gen{g}$ with $1\mapsto g$. Then $h(g^\eps)=h(g)^\eps$ for every homomorphism $h$, and $(g^\eps)^\eps=g^\eps$, because $\eps^2=\eps$. We have $t^\eps=t$ for $t\in C_2$ and $t^\eps=1$ for $t\in C_3$.

For a set $Y$ let $R_Y$ be the quotient of the free profinite group with basis $Y$ by the closed normal subgroup generated by all $y^{-1}y^\eps$. So a map $u$ from $Y$ to a profinite group extends to a homomorphism on $R_Y$ if and only if it converges to $1$ and satisfies $u(y)^\eps=u(y)$ for all $y\in Y$.

\begin{proposition}\label{prop:variant}
Let $Y$ be an uncountable set. Then Theorem~\ref{thm:main} holds for $H=\Fh_\omega*R_Y$ in place of $G$, and $H$ does not satisfy the first axiom of countability.
\end{proposition}

\begin{proof}
The set $\Hom(H,C_2)$ is uncountable, and $\Hom(H,C_3)$ is countable, because all homomorphisms $H\to C_3$ are trivial on $Y$. So the proof of Lemma~\ref{lem:nonfree} applies to $H$. For a finite subset $A=\{\eta_1,\dots,\eta_k\}$ of $Y$ with $k$ elements let $M_A$ be the kernel of the homomorphism $R_Y\to R_A$ that is the identity on $A$ and trivial on $Y\setminus A$. As in the proof of Theorem~\ref{thm:main}, the family of all $M_A$ has trivial intersection, and $M_{A\cup B}\subseteq M_A\cap M_B$. The group $R_A$ is a finite free profinite product of groups isomorphic to $\prod_{\ell\ne3}\Z_\ell$, which is a direct factor of $\Zh$. So $R_A$ is finitely generated and projective, and Theorem~\ref{thm:general} applies.
\end{proof}

In this case we can take the free profinite group $D$ with basis $a_1,\dots,a_n,c_1,\dots,c_k$, the homomorphism $r\colon D\to\Fh_n*R_A$ with $r(a_i)=x_i$ and $r(c_j)=\eta_j$, and the section $s$ with $s(x_i)=a_i$ and $s(\eta_j)=c_j^\eps$. Since $s(r(a_i))=a_i$, spare generators are needed only for the $c_j$, and we can replace \eqref{eq:f} by
\begin{equation}\label{eq:variant}
\begin{gathered}
x_i\mapsto a_i\quad(1\le i\le n),\qquad\eta_j\mapsto c_j^\eps,\qquad x_{n+j}\mapsto(c_j^\eps)^{-1}c_j\quad(1\le j\le k),\\
x_i\mapsto1\quad(i>n+k),\qquad y\mapsto1\quad(y\in Y\setminus A).
\end{gathered}
\end{equation}
The rest of the proof of Theorem~\ref{thm:general} does not change.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
A positive answer to Problem 15.59 has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement says that there is a profinite group $G$ with the following properties. It has no basis in the sense of our conventions, and it does not satisfy the first axiom of countability. There is a nonempty family of closed normal subgroups $N_i$ of $G$ such that any two of them contain a third one, every $G/N_i$ is a free profinite group with a finite nonempty basis, the ranks of the groups $G/N_i$ are unbounded, and the natural map from $G$ to the inverse limit of the groups $G/N_i$ is an isomorphism of topological groups. There are no other hypotheses. The proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal proof uses the group $H$ of Proposition~\ref{prop:variant} with $Y=\mathbb R$ and the maps \eqref{eq:variant} for $n\ge1$. It realizes $H$ as the closed subgroup of the product of the target groups of these maps that is generated by the images of the elements of $X\cup Y$, and it obtains $g^\eps$ as a limit of the powers $g^{3^k}$ along an ultrafilter on the positive integers that is idempotent for addition. The limit of $3^k$ in $\Zh$ along this ultrafilter is then an idempotent. Its component in $\Z_3$ is $0$ and its other components are units, so it is $\eps$. Theorem~\ref{thm:main} for Jarden's group, Theorem~\ref{thm:general}, Proposition~\ref{prop:gap} and Corollary~\ref{cor:proC} have not been formalized. The files are available at \url{https://coldharvest.io/run/110}.

\subsection*{Use of AI}
The mathematics in this paper that goes beyond \cite{Jar95} was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline of a positive answer for a different group, which was built by a transfinite recursion. It contained the idea of lifting a map from a projective factor to a free profinite group of finite rank and using spare free generators to make the lifted map surjective.
\item GPT-6.3 Astra (OpenAI), given that outline, found Jarden's remark and wrote and criticized a proof for Jarden's group with $p=2$ and $m=\aleph_1$, in run 110 of ColdHarvest, a public record of AI attempts on open problems. That proof uses maps similar to \eqref{eq:variant}, with elements found by a compactness argument in place of the $c_j^\eps$. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra wrote the Lean proof and found the variant of Section~\ref{sec:variant} for it. In a separate session, the same model compared the formal statement with the problem.
\item Claude Opus 5.6 checked the proof, extended the result to all $p$ and $m$, found Proposition~\ref{prop:gap} and Corollary~\ref{cor:proC}, and drafted the text of this paper. GPT-6.3 Astra checked the draft, pointed out Open Question~9.5.2 of \cite{RZ10}, and suggested the shorter proof given here, which uses sections of maps onto projective groups. Claude Opus 5.6 stated it in the generality of Theorem~\ref{thm:general}.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
The answer to Mel'nikov's question, and the group $G$, are in Jarden's paper~\cite{Jar95}; what we add is the inverse system and the statements that we derive from its construction. We read \cite{Jar95} in the version on its author's web page, where the remark is on page~13. We know \cite{Mel80} only from its review and from \cite{Jar95}. Of \cite{RZ10} we consulted only the list of open questions; the facts for which we refer to this book are standard. We found no other answer to the question in searches through December 24, 2026, but those searches were not exhaustive. In particular, we have not been able to consult the book \emph{Field Arithmetic} by M.~D.~Fried and M.~Jarden. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}